\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}

\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}

\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}

\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\figcaption}[2]{\par\vspace{2pt}{\small\bd{Figure #1.}\enspace #2\par}\vspace{5pt}}

\newenvironment{leantable}[1][Lean name]{\par\addvspace{6pt}\noindent\begin{minipage}{\linewidth}\centering\small
  \renewcommand{\arraystretch}{1.12}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.77\linewidth}@{\hspace{4mm}}l@{}}\toprule
  {\sffamily\bfseries #1}&{\sffamily\bfseries In this paper}\\\midrule}{\bottomrule\end{tabular}\end{minipage}\par\addvspace{8pt}}

\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Odd tiles in a perfect squared square},pdfsubject={Sharp parity bounds for integer dissections},pdfkeywords={perfect squared squares, parity, dissection, Lean 4}}
\field{TILINGS}\version{Version 3}\paperdate{23 December 2026}
\shorttitle{Odd tiles in a perfect squared square}
\footlinks{\href{\proofurl}{Lean proof}\slashsep\href{\paperurl}{Verification instructions}}
\newcommand{\base}{https://github.com/Sinity/odd-tiles/blob/e2ff645a7f82769428ab3acf2ed587538d7935f1}
\newcommand{\proofurl}{\base/Solution.lean}
\newcommand{\paperurl}{\base/README.md}
\newcommand{\catalogue}{https://www.squaring.net/sq/ss/s-pss.html}
\newcommand{\examples}{https://mathworld.wolfram.com/PerfectSquareDissection.html}
\begin{document}
\papertitle{Odd tiles in a perfect\\squared square}{Directed by Sinity. Mathematical proof, Lean code and text by AI systems. No human mathematical review.}
\noindent\textbf{Merged into} \href{https://hexagonmath.org/2612.05700}{\emph{Odd tiles and the gcd of a perfect squared square}} (Hexagon 2612.05700), which contains all results of this paper. The text of version~2 follows unchanged.\par\medskip

A \emph{perfect squared square} is a square dissected into at least two smaller squares
of different integer sides, with parallel edges. How many of the tiles must have odd side? None, if we may double all lengths. So first divide
all lengths by the greatest common divisor of the tile sides; the dissection is then called \emph{reduced}. Integer sides are no
restriction: a dissection with different real sides becomes one with integer sides after scaling (Section~4).

\thmbox{THEOREM}{\large\color{ink}Every reduced perfect squared square has at least
\textbf{\textcolor{jade}{eight}} odd tiles if its side is even and at least
\textbf{\textcolor{lacquer}{nine}} if its side is odd. Both bounds are sharp.}
\vspace{4pt}

\noindent\begin{minipage}[t]{.487\linewidth}\centering
\begin{tikzpicture}[x=0.618182mm,y=0.618182mm]
\filldraw[fill=paper,draw=white,line width=.5pt] (0,0) rectangle ++(60,60);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (30,30) {60};
\filldraw[fill=paper,draw=white,line width=.5pt] (60,0) rectangle ++(50,50);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (85,25) {50};
\filldraw[fill=jade,draw=white,line width=.5pt] (60,50) rectangle ++(23,23);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (71.5,61.5) {23};
\filldraw[fill=jade,draw=white,line width=.5pt] (83,50) rectangle ++(27,27);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (96.5,63.5) {27};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,60) rectangle ++(24,24);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (12,72) {24};
\filldraw[fill=paper,draw=white,line width=.5pt] (24,60) rectangle ++(22,22);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (35,71) {22};
\filldraw[fill=paper,draw=white,line width=.5pt] (46,60) rectangle ++(14,14);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{9.3}{13}\selectfont] at (53,67) {14};
\filldraw[fill=jade,draw=white,line width=.5pt] (60,73) rectangle ++(7,7);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (63.5,76.5) {7};
\filldraw[fill=paper,draw=white,line width=.5pt] (67,73) rectangle ++(16,16);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{10.7}{13}\selectfont] at (75,81) {16};
\filldraw[fill=paper,draw=white,line width=.5pt] (46,74) rectangle ++(8,8);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (50,78) {8};
\filldraw[fill=paper,draw=white,line width=.5pt] (54,74) rectangle ++(6,6);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (57,77) {6};
\filldraw[fill=paper,draw=white,line width=.5pt] (83,77) rectangle ++(12,12);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{8.0}{13}\selectfont] at (89,83) {12};
\filldraw[fill=jade,draw=white,line width=.5pt] (95,77) rectangle ++(15,15);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{10.0}{13}\selectfont] at (102.5,84.5) {15};
\filldraw[fill=jade,draw=white,line width=.5pt] (54,80) rectangle ++(13,13);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{8.7}{13}\selectfont] at (60.5,86.5) {13};
\filldraw[fill=paper,draw=white,line width=.5pt] (24,82) rectangle ++(2,2);
\filldraw[fill=paper,draw=white,line width=.5pt] (26,82) rectangle ++(28,28);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (40,96) {28};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,84) rectangle ++(26,26);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (13,97) {26};
\filldraw[fill=paper,draw=white,line width=.5pt] (67,89) rectangle ++(4,4);
\filldraw[fill=jade,draw=white,line width=.5pt] (71,89) rectangle ++(21,21);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (81.5,99.5) {21};
\filldraw[fill=jade,draw=white,line width=.5pt] (92,89) rectangle ++(3,3);
\filldraw[fill=paper,draw=white,line width=.5pt] (92,92) rectangle ++(18,18);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (101,101) {18};
\filldraw[fill=jade,draw=white,line width=.5pt] (54,93) rectangle ++(17,17);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{11.3}{13}\selectfont] at (62.5,101.5) {17};
\draw[ink,line width=.45pt] (0,0) rectangle (110,110);
\end{tikzpicture}

\vspace{5pt}\orient{EVEN BOARD}\par
{\sffamily\small Side 110\enspace$\cdot$\enspace22 tiles\enspace$\cdot$\enspace\textcolor{jade}{\bfseries 8 odd}}
\end{minipage}\hfill
\begin{minipage}[t]{.487\linewidth}\centering
\begin{tikzpicture}[x=0.489209mm,y=0.489209mm]
\filldraw[fill=paper,draw=white,line width=.5pt] (0,0) rectangle ++(80,80);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (40,40) {80};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (80,0) rectangle ++(59,59);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (109.5,29.5) {59};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (80,59) rectangle ++(21,21);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{11.1}{13}\selectfont] at (90.5,69.5) {21};
\filldraw[fill=paper,draw=white,line width=.5pt] (101,59) rectangle ++(38,38);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (120,78) {38};
\filldraw[fill=paper,draw=white,line width=.5pt] (0,80) rectangle ++(26,26);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (13,93) {26};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (26,80) rectangle ++(19,19);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{10.0}{13}\selectfont] at (35.5,89.5) {19};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (45,80) rectangle ++(15,15);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{7.9}{13}\selectfont] at (52.5,87.5) {15};
\filldraw[fill=paper,draw=white,line width=.5pt] (60,80) rectangle ++(14,14);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{7.4}{13}\selectfont] at (67,87) {14};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (74,80) rectangle ++(27,27);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (87.5,93.5) {27};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (60,94) rectangle ++(1,1);
\filldraw[fill=lacquer,draw=white,line width=.5pt] (61,94) rectangle ++(13,13);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.9}{13}\selectfont] at (67.5,100.5) {13};
\filldraw[fill=paper,draw=white,line width=.5pt] (45,95) rectangle ++(16,16);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{8.5}{13}\selectfont] at (53,103) {16};
\filldraw[fill=paper,draw=white,line width=.5pt] (101,97) rectangle ++(18,18);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{9.5}{13}\selectfont] at (110,106) {18};
\filldraw[fill=paper,draw=white,line width=.5pt] (119,97) rectangle ++(20,20);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{10.6}{13}\selectfont] at (129,107) {20};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (26,99) rectangle ++(7,7);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (29.5,102.5) {7};
\filldraw[fill=paper,draw=white,line width=.5pt] (33,99) rectangle ++(12,12);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.3}{13}\selectfont] at (39,105) {12};
\filldraw[fill=lacquer,draw=white,line width=.5pt] (0,106) rectangle ++(33,33);
\node[inner sep=0pt,text=white,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (16.5,122.5) {33};
\filldraw[fill=paper,draw=white,line width=.5pt] (61,107) rectangle ++(32,32);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (77,123) {32};
\filldraw[fill=paper,draw=white,line width=.5pt] (93,107) rectangle ++(8,8);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{6.2}{13}\selectfont] at (97,111) {8};
\filldraw[fill=paper,draw=white,line width=.5pt] (33,111) rectangle ++(28,28);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (47,125) {28};
\filldraw[fill=paper,draw=white,line width=.5pt] (93,115) rectangle ++(24,24);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{12}{13}\selectfont] at (105,127) {24};
\filldraw[fill=paper,draw=white,line width=.5pt] (117,115) rectangle ++(2,2);
\filldraw[fill=paper,draw=white,line width=.5pt] (117,117) rectangle ++(22,22);
\node[inner sep=0pt,text=muted,font=\sffamily\bfseries\fontsize{11.6}{13}\selectfont] at (128,128) {22};
\draw[ink,line width=.45pt] (0,0) rectangle (139,139);
\end{tikzpicture}

\vspace{5pt}\textcolor{lacquer}{\smallcapline{ODD BOARD}}\par
{\sffamily\small Side 139\enspace$\cdot$\enspace23 tiles\enspace$\cdot$\enspace\textcolor{lacquer}{\bfseries 9 odd}}
\end{minipage}

\vspace{7pt}
\figcaption{1}{Two known equality cases, drawn from the coordinates checked in Lean.
Dark tiles have odd sides. Tiles of side below six carry no label; the odd ones
among them are the tile of side~3 on the left and the tile of side~1 on the right.
The left dissection is due to A.\,J.\,W.~Duijvestijn \cite{1}. The right one is listed in \cite{2}.}

\subsection*{From the tables to a proof}
Anderson's catalogue \cite{2} records these minima in the data and discusses
DeVincentis's observation about area modulo four. That congruence still
allows four odd tiles on an even board and five on an odd board. We
exclude both by counting along rows and columns. The proof applies even
when a proper subset of the tiles forms another rectangle.

\parttitle{1}{Three alternating sums}
Write $n$ for the reduced side of the board, $O$ for the set of odd tile
sizes, $k=|O|$ and $e=n\bmod 2$. Since the sizes have gcd one, $k>0$.
Counting area modulo four gives
\[
                   k\equiv n^2\equiv e\pmod 4.
\]
Use the lower left corner of the board as the origin. All tile coordinates
are integers. Indeed, a horizontal line through the interior of a tile,
avoiding all horizontal edges, reaches the tile after traversing a sum
of whole tile widths. A vertical line gives the same conclusion for heights.

\subsection*{Columns and rows}
Write $(x_i,y_i)$ for the lower left corner of the tile of side $i$.
A row or column means a unit strip. Give its cells signs $+1,-1,+1,\ldots$ from
bottom to top. The sum is $e$. Even tiles cancel, while each odd tile
contributes the sign of its first cell. With $C$ the odd sizes meeting
any fixed column and $R$ those meeting any fixed row, we have
\begin{equation}
        \sum_{i\in C}(-1)^{y_i}=e,\qquad
        \sum_{i\in R}(-1)^{x_i}=e .
\end{equation}
In particular, $|C|$ and $|R|$ have parity $e$. A row and a column
have at most one tile in common, since such a tile must contain their
intersection cell. Thus $|R\cap C|\le 1$.

\subsection*{The whole board}
Give the unit cell at $(x,y)$ the sign $(-1)^{x+y}$. The sum over a square
factors as the product of two one-dimensional sums. On the whole board
this gives $e^2=e$, so
\begin{equation}
                    \sum_{i\in O}(-1)^{x_i+y_i}=e .
\end{equation}

\parttitle{2}{An even board}
Consider the largest odd tile. The area congruence already gives at least four odd tiles, so the largest spans more than one column. Each of its extreme columns needs another
odd tile by (1). No smaller tile can meet both columns, so these witnesses
are distinct. Likewise the two extreme rows require two distinct witnesses.
No column witness can serve as a row witness, because their intersection
cell belongs to the largest odd tile.

Thus there are at least five odd tiles. Since their number is a multiple
of four, there must be at least eight.\pmark

\vspace{8pt}
\noindent\begin{minipage}[c]{.31\linewidth}
\begin{tikzpicture}[x=.675mm,y=.675mm]
  \foreach \u/\v/\d in {0/23/7,0/0/23,35/27/15,11/39/21}
    {\draw[draw=jade,fill=sea,line width=.5pt] (\u,\v) rectangle ++(\d,\d);
     \node[text=jade,inner sep=0pt,font=\sffamily\bfseries\scriptsize] at (\u+\d/2,\v+\d/2) {\d};}
  \draw[fill=jade,draw=jade] (23,0) rectangle ++(27,27);
  \node[text=white,font=\sffamily\bfseries] at (36.5,13.5) {27};
  \draw[draw=lacquer,line width=.8pt] (23.5,27)--(23.5,39) (7,26.5)--(23,26.5);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.68\linewidth}
{\small\bd{Figure 2.}\enspace Four witnesses. In the side-110 example, the largest odd tile has side~27.
Its leftmost and rightmost columns meet the tiles of sides~21 and~15.
Its bottom and top rows meet those of sides~23 and~7 (Lean: \lean{four_witnesses}).
Only these five tiles are shown. The lines continue the two strips
through the omitted tiles.\par}
\end{minipage}\par\vspace{6pt}

\parttitle{3}{An odd board}
Every row and column meets an odd tile. A single odd tile would therefore
fill the board. Below nine the area congruence leaves just one possibility.
Suppose there are five odd tiles.

\subsection*{Counting triple strips}
The total number of incidences of odd tiles with columns equals the sum
of their side lengths. The same is true for rows. A column meeting all
five would force every row to meet exactly one, since a row and column
share at most one tile. The row total would then be $n$ and the column
total at least $n+4$, which is impossible. Interchanging rows and columns
excludes a row meeting all five.

Thus every row and column meets one or three odd tiles. Call a strip
meeting three \emph{triple}. There are equally many triple rows and triple
columns, say $b$ of each, since both incidence totals are $n+2b$.

\subsection*{Two tiles forced to have the same size}
A triple row and a triple column together meet all five odd tiles, because
their two sets of three share at most one. Any odd tile that misses a
triple row must therefore meet every triple column. One that meets every
triple row already has side at least $b$. In either case its side is at
least $b$.

By (2), exactly two of the five odd tiles have negative checkerboard
sign. For either such tile, one of $x_i,y_i$ is odd. If $y_i$ is odd,
the tile contributes $-1$ in each column it meets. For (1) to sum to
$+1$, each such column must be triple. Hence $i\le b$. If $x_i$ is odd
the rows give the same conclusion.

Both negative tiles now have side exactly $b$, contradicting distinctness.
This proves the odd-board bound.\pmark

\parttitle{4}{Real sides}
\stmt{COMMENSURABILITY}Let a rectangle with real sides $W,H$ be dissected into at least two squares with different real sides. Then
all sides are rational multiples of $W$, and after scaling the board and the tiles have integer sides and integer corners.\upr

\pf Let the tiles have sides $s_i$, and suppose that some $s_j$ is not a rational multiple of $W$. Then there is a
$\mathbb Q$-linear map $f$ to $\mathbb Q$, on the rational span of the finitely many coordinates, with $f(W)=0$ and $f(s_j)\ne0$. Extend all edges of the tiles to lines across the rectangle, which cuts
everything into small rectangles, and give an $a\times b$ rectangle the value $f(a)f(b)$. Since $f$ is additive, the values of the small rectangles add up to the value of each tile and of the whole rectangle. So
\[
\sum_i f(s_i)^2=f(W)f(H)=0,
\]
against $f(s_j)\ne0$. Hence $s_i=r_iW$ with rational $r_i$, and $H=W\sum_i r_i^2$ by comparing areas. Scale to make $W$, $H$ and all sides integers. The corners are then
integers by Section~1.\pmark

The rationality of $W/H$ is a theorem of Dehn \cite{3}, and the area function $f(a)f(b)$ is that of Hadwiger and Pokrovskii, as presented in \cite{4}. Our paper on the tile gcd \cite{5} gives a second proof, which moves the tiles, and
which is the one checked in Lean.

\parttitle{5}{Sharpness and verification}

Both dissections in Figure~1 have gcd one. Their odd sizes are
\par\vspace{3pt}
\begingroup\renewcommand{\arraystretch}{1.24}
\noindent\begin{tabular}{@{}l@{\hspace{20pt}}l@{}}
\textcolor{jade}{\sffamily\bfseries Side 110} & $3,\; 7,\; 13,\; 15,\; 17,\; 21,\; 23,\; 27$\\
\textcolor{lacquer}{\sffamily\bfseries Side 139} & $1,\; 7,\; 13,\; 15,\; 19,\; 21,\; 27,\; 33,\; 59$.
\end{tabular}\par\endgroup
\vspace{3pt}
The \href{\base/Challenge.lean}{formal statement}
and \href{\proofurl}{proof} give the lower bound and verify the two examples
on the integer grid, including containment, disjointness and area.
All three statements
passed Comparator with Lean~4.37.1, con-ron and Nanoda.
The step from real to integer coordinates in Section~4 and the claims of Figure~2 are proved in a second Lean project, on the
\href{https://github.com/Sinity/tile-gcd/tree/ce44d8968e59d1157bfce3cf8a01b54d2b534754}{tile gcd}, as \lean{TileGcd.exists_rect} and \lean{TileGcd.Witness.four_witnesses}. They were not part of the Comparator run for the three statements above.

\begin{leantable}
\lean{SquareParity.lowerBound} & lower bounds\\
\lean{SquareParity.example110}, \lean{SquareParity.example139} & Figure~1, sharpness\\
\lean{TileGcd.exists_rect} & Section 4\\
\lean{TileGcd.Witness.four_witnesses} & Figure 2\\
\end{leantable}

\references
\bibentry{1}{E.\,W.~Weisstein, \href{\examples}{\emph{Perfect square dissection}}, MathWorld.
First side-110 code.}
\bibentry{2}{S.~E.~Anderson, \href{\catalogue}{\emph{`Special' perfect squared squares}}, squaring.net.
See the section ``Element parity counts in PSSs'' and the side-139 code beginning
$80,59,21,38$.}
\bibentry{3}{M.~Dehn, \href{https://doi.org/10.1007/BF01444289}{\emph{\"Uber Zerlegung von Rechtecken in Rechtecke}}, Math.\ Ann. \textbf{57} (1903), 314--332.}
\bibentry{4}{C.~Freiling and D.~Rinne, \href{https://intlpress.com/site/pub/files/_fulltext/journals/mrl/1994/0001/0005/MRL-1994-0001-0005-a003.pdf}{\emph{Tiling a square with similar rectangles}}, Math.\ Res.\ Lett. \textbf{1} (1994), 547--558, Section~3.}
\bibentry{5}{Sinity, \href{https://hexagonmath.org/2612.05700}{\emph{The tile gcd of perfect squared rectangles under deletion}}, Hexagon 2612.05700, version~5, Theorem~2.2.}
\provenance{Sinity directed the project and maintains the
\href{\paperurl}{formalization}. OpenAI Codex (GPT-6.3 Astra)
developed the argument, proof code and exposition of Sections 1 to~3. Anthropic Claude (Opus~5.6) added Section~4 and its Lean proof. No human mathematical
review or claim of priority is implied.}
\end{document}